\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,enumitem}
\usepackage{microtype,needspace}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Superpolynomial Tree-Like Cutting Planes Lower Bounds and Stabbing Planes Depth for Cubic Tseitin Formulas},
  pdfauthor={Qian Peng and Peiwei Wu}
}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{mainthm}{Main theorem}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\HH}{\mathcal H}
\newcommand{\BB}{\mathcal B}
\newcommand{\sdiff}{\mathbin{\triangle}}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\vol}{vol}

\title{Superpolynomial Tree-Like Cutting Planes Lower Bounds and Stabbing Planes Depth for Cubic Tseitin Formulas}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 30, 2026}

\begin{document}
\maketitle

\begin{abstract}
On an explicit family of \(n\)-vertex cubic expanders, every tree-like Cutting Planes refutation of an odd-charge Tseitin formula requires \(\exp(\Omega(\log^2 n/\log\log n))\) lines, even with unrestricted integer coefficients.
This rules out polynomial tree-like length at bounded degree, answering a question of Fleming et al.
The result follows from a Stabbing Planes depth lower bound of \(\Omega(\log^2 n/\log\log n)\), within a factor of \(O(\log\log n)\) of the known upper bound.
For DAG-like Cutting Planes of length \(s\) and line space \(\ell\) we obtain \(\ell\log(s+1)=\Omega(\log^2 n/\log\log n)\).
We compare distributions of edge assignments with small odd sets of violated vertices.
Fourier analysis limits how many independent cuts a path can distinguish, and signed interpolation cancels the effect of small changes to their shores.
Concentration leaves only polylogarithmically many relevant scales per threshold, independently of coefficient size.
On the same expanders the optimal enumerative branching size is \(\exp(\Theta(\log^2 n))\).
For every odd-charge subcubic graph we construct a syntactic Cutting Planes refutation with at most \(2^{b_n}\) lines and \(b_n=\tfrac12(\log_2 n)(\log_2 n+1)+O(1)\) magnitude bits per entry.
At bounded degree, the quasipolynomial upper bound of Dadush and Tiwari excludes \(2^{n^\varepsilon}\) lower bounds for unrestricted Cutting Planes for every fixed \(\varepsilon>0\).
Polynomial DAG-like length and a \(2^{\Omega(n)}\) tree-like lower bound remain open on these expanders.
\end{abstract}

\section*{Introduction}

Suppose that just one vertex \(v\) of a cubic graph carries charge one.
Setting every edge bit to zero satisfies every parity equation except the one at \(v\).
How long can this assignment survive in a branching proof?
The clause forbidding \(000\) forces the incident sum at \(v\) to be at least one throughout the real relaxation.
An enumerative tree can omit the answer zero. A threshold test closes the branch on which the sum is at most zero.

Flipping the bits along a path from \(v\) moves the violation to the other endpoint.
It changes the parity of the sum across exactly those cuts that separate the endpoints.
If \(S\) is any set of vertices and \(J\) is the set at which an assignment violates parity, then
\[
 \sum_{e\in\delta S} x_e
 \equiv \sum_{v\in S}\chi_v+|S\cap J| \pmod 2,
\]
where \(\chi_v\) is the charge at \(v\) and \(\delta S\) is the edge boundary.
For a single violation, the parity of one integer answer therefore locates it on one side of an arbitrary cut.

We first show where a Cutting Planes proof can reuse a line.
We then ask how a tree can locate a violation when each query reveals an exact integer value, and what changes when it reveals only a threshold comparison.

\subsection*{What can be proved without sharing lines?}

Cutting Planes (CP) derives integer inequalities by addition, positive integer scaling, and division with rounding.
In a tree-like proof, using a derived inequality twice costs two derivations.
Stabbing Planes (SP) branches on an integer inequality and its integral negation.
All lower bounds allow integer coefficients of arbitrary bit length.
We write \(n\) for the number of vertices.

\begin{mainthm}
There is an explicit infinite family of simple \(3\)-regular edge expanders on which the following bounds hold for every odd charge, with uniform constants.
Every SP refutation of the ordinary edge-variable Tseitin formula has depth
\(\Omega(\log^2 n/\log\log n)\).
Consequently every tree-like CP refutation has
\(\exp(\Omega(\log^2 n/\log\log n))\) line occurrences.
Every DAG-like CP refutation taking \(s\) steps with at most \(\ell\) simultaneously live lines satisfies
\[
 \ell\log(s+1)=\Omega\!\left(\frac{\log^2 n}{\log\log n}\right).
\]
\end{mainthm}

Fleming, G\"o\"os, Impagliazzo, Pitassi, Robere, Tan, and Wigderson
\cite[Section~6, p.~30]{branchcut} ask about polynomial-size CP proofs of Tseitin and, separately, about short tree-like proofs.
The Main theorem rules out polynomial tree-like length even for a linear-size CNF on the original edge variables.
A DAG-like proof with polynomially many steps must use \(\Omega(\log n/\log\log n)\) live lines at some point.
Whether polynomial length is possible with unrestricted reuse remains open.
For maximum degree \(\Delta\ge1\), Dadush and Tiwari
\cite[Theorem~3]{dt} give CP length \(2^\Delta(n\Delta)^{O(\log n)}\).
At bounded degree this already excludes a \(2^{n^\varepsilon}\) lower bound for every fixed \(\varepsilon>0\).
The degree restriction matters even for counting premises.
If \(G-v\) is connected, each forbidden pattern at \(v\) extends to an assignment satisfying every other clause.
Indeed, after fixing the incident bits the residual charge on \(G-v\) is even, so a spanning tree suffices to complete the assignment.
Thus each of the \(2^{\deg v-1}\) clauses at such a vertex of positive degree is indispensable.

For tree-like proofs, the gap to exhaustive search of size \(2^{O(n)}\) leaves open whether \(2^{\Omega(n)}\) lines are necessary.

Beame et al.\ \cite[Theorem~6]{sp} give SP depth \(O(\Delta+\log^2 n)\) for graphs of maximum degree \(\Delta\).
The enumerative description of this argument in Dadush and Tiwari
\cite[Section~4.1]{dt} gives the same \(O(\log^2 n)\) depth at bounded degree by binary search.
Dantchev, Galesi, Ghani, and Martin~\cite[Corollary~3.24 and Theorem~4.12]{dggm} proved a logarithmic SP depth lower bound for complete graphs and a lower bound of \(\Omega(r^{1.04})\) queries for the \(r\times r\) grid.
A depth-\(d\) binary tree has at most \(2^d-1\) queries, so the grid bound gives depth \(\Omega(\log r)=\Omega(\log n)\) already at bounded degree.
On our cubic expanders the lower bound is superlogarithmic and within a factor of \(O(\log\log n)\) of the upper bound.
The passage from depth to the two CP conclusions is due to Beame et al.\ \cite[Theorems~13 and~14]{sp}.

\subsection*{Why the edge variables matter}

Impagliazzo, Pitassi, and Urquhart~\cite[Theorem~6]{ipu} proved a tree-like CP size lower bound of \(2^{\Omega(N/\log^3 N)}\) for a matching principle on \(N\) vertices, where \(3\mid N\).
Their argument uses the randomized communication complexity of finding a violated clause.
For Tseitin on the original edge bits, clause search has a short deterministic protocol for \emph{every} partition of the edges between two players.
Each player forms the vector of incident parities of their own bits. One adds the public charge vector modulo two.
The two vectors now differ in an odd number of positions.
Exchanging parities on half the remaining positions identifies a half with an odd number of disagreements.
After \(O(\log n)\) bits the players have located a defective vertex. On a cubic graph three more bits identify the violated clause.

Pudl\'ak~\cite{pudlak} used interpolation with monotone real circuits to prove lower bounds on CP length.
Hrube\v{s} and Pudl\'ak~\cite[Theorems~1 and~2]{hp} used monotone real circuits for unsatisfiability certificates to show that random \(k\)-CNFs with \(O(n2^k)\) clauses require semantic CP size \(2^{n^{\Omega(1)}}\) with high probability when \(k\) is at least a sufficiently large multiple of \(\log n\).
Garg, G\"o\"os, Kamath, and Sokolov~\cite[Corollary~3.4]{ggks} turned resolution width lower bounds into CP length lower bounds by composing the variables with an index gadget.
The SP depth lower bound of Beame et al.\ \cite[Theorem~21]{sp} likewise concerns a gadget composition of Tseitin.
The issue here is what inequalities can certify directly on the edge bits.

For DAG-like CP, de Rezende, Nordstr\"om, and Vinyals~\cite[Theorems~1 and~2]{dnv} proved length--space trade-offs on lifted pebbling formulas with unrestricted coefficients.
They count simultaneously stored inequalities and ask about Tseitin on long, narrow grids.
Our product bound concerns the same resources on unlifted Tseitin formulas over cubic expanders.

Depth in a CP derivation measures a different resource.
Fleming et al.\ \cite[Theorems~1.1, 1.3, and~1.5]{branchcut} proved that CP and facelike SP are polynomially equivalent, gave quasipolynomial CP proofs for CNF encodings of inconsistent linear systems over prime fields, and proved a linear semantic CP depth lower bound for certain Tseitin formulas.
The supercritical size--depth trade-off of de Rezende et al.\ \cite[Theorem~2.15]{rezende} concerns semantic CP derivations for \(3\)-CNFs obtained by index lifting.
Here depth counts SP queries along a path, and the resource paired with CP length counts live inequalities.

\subsection*{\texorpdfstring{F\kern0.04em rom}{From} one violation to a distribution of violations}

A path that retains appreciable mass can distinguish only a few independent cuts up to small changes of shore.
Yet for a single uniform defect, moving one vertex across the cut changes \(\E(-1)^{|S\cap J|}\) by \(2/n\) in absolute value.
We need errors smaller than any inverse polynomial.
If a shore meets the pool of possible locations in \(s\) vertices, the expected sign for \(d\) uniformly chosen distinct defects is a polynomial in \(d\) of degree at most \(s\).
For small \(s\), interpolation at zero from \emph{odd} values of \(d\) cancels the error exactly.
The weights are signed, so estimates that rely on positivity must be made for each ordinary probability distribution first.

For an equality query, all possible answers have the same Fourier domain.
We use this fact to choose the available defect locations before committing to an answer.
For a threshold, the amount by which the query succeeds can vary over arbitrarily many orders of magnitude as the coefficients grow.
A concentration estimate leaves only polylogarithmically many relevant dyadic scales.
Examining them from large to small makes their Fourier parameter boxes nested.
This nesting allows the same defect locations to serve for all the comparisons needed at one node.

Part~I gives a direct CP construction and identifies the lines it reuses.
The lower bounds begin independently in Part~II with the optimal size of enumerative trees, where each integer answer has its own child.
Part~III treats binary thresholds and derives the CP consequences.

\subsection*{The Tseitin relaxation}

We remove loops before forming the CNF, since each loop contributes twice to its parity equation.
In the resulting graph \(G=(V,E)\), write \(n=|V|\) and \(m=|E|\). Parallel edges have distinct variables.
The charge \(\chi\in\F_2^V\) has odd weight. In integer inequalities each \(\chi_v\) denotes its representative in \(\{0,1\}\).
Writing \(I_v\) for the incident edges at \(v\), we require
\(\sum_{e\in I_v}x_e=\chi_v\) over \(\F_2\).
Each edge occurs twice, so these equations are inconsistent.
On a connected graph any even charge is feasible. Indeed, fixing a spanning tree and assigning arbitrary bits to all edges outside it leaves a unique completion, found by eliminating leaves. The last equation holds by the total parity.

For a pattern \(u\) on a set of edges we write
\[
 D_u(x)=\sum_{e:\,u_e=0}x_e+\sum_{e:\,u_e=1}(1-x_e).
\]
The polytope \(P\) is given by \(0\le x_e\le1\) and the clauses \(D_u(x)\ge1\) for each \(v\) and each pattern on \(I_v\) of parity different from \(\chi_v\).
These inequalities are the axioms of CP. A refutation derives a contradiction, which we normalize to \(0\ge1\).
We use natural logarithms unless the base is indicated.

\part{A syntactic Cutting Planes construction}

The obstruction to a direct parity argument is visible at an even cubic vertex.
Its legal triples are \(000,011,101,110\).
For a legal Boolean triple, an incident sum of at least one must be at least two.
Yet the midpoint \((1/2,1/2,0)\) of \(000\) and \(110\) belongs to the local polytope and has sum one.
To exploit the Boolean implication in CP we carry its hypothesis as an already derived inequality.

\begin{theorem}\label{thm:upper}
For every odd-charge graph of maximum degree at most three, including disconnected multigraphs, there is a uniform syntactic CP refutation in the original variables with at most \(2^{b_n}\) lines including premises, where
\[
 b_n=\tfrac12(\log_2 n)(\log_2 n+1)+O(1).
\]
Each coefficient and right-hand side uses at most \(b_n\) magnitude bits.
Multipliers and divisors use \(O(\log(n+1))\) bits.
\end{theorem}

The elementary rules are addition of two inequalities, multiplication by a positive integer, and division
\[
 da\cdot x\ge b\quad\Longrightarrow\quad
 a\cdot x\ge\lceil b/d\rceil
 \qquad(d\in\Z_{>0},\ a\in\Z^m,\ b\in\Z).
\]
In an affine slack \(G\ge0\), division floors the constant term after dividing it by \(d\).
Congruence of affine forms is coefficientwise, including the constant.
It will tell us when a division produces a gain of one.

\subsection*{Rounding with a proved hypothesis}

The expressions
\[
 Z_v=\sum_{e\in I_v}x_e-\chi_v,\qquad Z_S=\sum_{v\in S}Z_v
\]
count internal edges of \(S\) twice. This convention gives exact additivity over disjoint vertex sets.
An isolated vertex of charge one supplies the empty clause.
Otherwise the local axioms give
\[
 0\le Z_v\le w_v,\qquad
 w_v=2\left\lfloor\frac{\deg v-\chi_v}{2}\right\rfloor\in\{0,2\}.
\]
For the lower row, charge one gives the all-zero clause, and charge zero permits summing lower box bounds.
For the upper row, an odd value of \(\deg v-\chi_v\) gives the all-one clause, and an even value permits summing upper box bounds.
An empty sum uses \(0\ge0\), obtained by adding the two box bounds on an edge and dividing by two.
If there is no edge, odd total charge has already supplied the empty clause.

\begin{proof}[Proof of Theorem~\ref{thm:upper}]
In this proof \(G\) denotes an affine slack. We show by induction on \(|S|\) that a proved row \(G\ge0\) satisfying
\begin{equation}\label{eq:guard}
 G\equiv Z_S-1\pmod 2,\qquad S\ne\varnothing,
\end{equation}
can be strengthened to \(G\ge1\).
At the root \(G=0\) satisfies \eqref{eq:guard} for \(S=V\), since the total charge is odd.

For a singleton \(S=\{v\}\), the useful intermediate rows are \(G+D_u\ge1\) for \emph{all} patterns \(u\) on \(I_v\).
A forbidden pattern contributes its clause directly by addition to \(G\ge0\).
For a legal pattern, \(D_u\equiv\sum_{e\in I_v}x_e+\chi_v\pmod 2\).
Thus every variable coefficient of \(G+D_u\) is even and its constant is odd.
Adding the nonnegative literals to \(G\ge0\), dividing by two, and scaling back by two lowers the constant by one, as desired.
The same division applies to an empty legal pattern.

If two rows correspond to \(p0\) and \(p1\), their last literals sum to one.
Addition gives \(2(G+D_p)+1\ge2\), and division gives \(G+D_p\ge1\).
Eliminating the incident bits in reverse order ends with \(G\ge1\).

For \(|S|>1\), a split \(S=A\sqcup B\) with \(|A|=\lfloor |S|/2\rfloor\) gives \(F=Z_A\) and \(w=\sum_{v\in A}w_v\).
We have \(F\ge0\) and \(w-F\ge0\) by addition.
The difficulty is to pass through the possible values of \(F\) without assuming \(F=j\).
For \(0\le j\le w\) consider the affine forms
\[
 H_j=(j+1)G+F-j.
\]
The coefficient \(j+1\) serves two purposes.
First, \(Z_S=Z_A+Z_B\) and \eqref{eq:guard} imply
\[
 H_j\equiv
 \begin{cases}
 Z_B-1 & j\text{ even},\\
 Z_A-1 & j\text{ odd}
 \end{cases}
 \pmod 2.
\]
Second, the improvement at \(j\) supplies the next hypothesis by a single addition, since
\[
 H_0=G+F,\qquad H_{j+1}=(H_j-1)+G.
\]
Starting with \(H_0\ge0\), induction therefore gives \(H_j\ge1\) successively for every \(j\).
Adding \(w-F\ge0\) at the last step gives \((w+1)G\ge1\), so division by \(w+1\) proves the claim, also when \(w=0\).
It is the same parent row \(G\ge0\) that is used at each advance.

\medskip
\noindent\emph{Line and coefficient counts.}
All interval bounds in a fixed bisection tree can be computed once in \(O(n\log(n+1))\) rows.
A nonsingleton call makes \(w+1\le |S|+1\) recursive calls and uses \(w+3\le3(w+1)\) other rows.
Charging those rows to its children and counting the bounded work at each singleton gives a constant number of rows per call on average.
Write \(\lambda=\log_2 n\), \(d=\lceil\lambda\rceil\), and
\[
 P_j=\prod_{i=0}^{j-1}\bigl(\lceil n/2^i\rceil+1\bigr)
 \qquad(0\le j\le d).
\]
At depth \(j\) there are at most \(P_j\) calls, each on at most \(\lceil n/2^j\rceil\) vertices.
Since successive products grow by at least a factor of two, their sum is at most \(2P_d\).
The rounding errors in the logarithm sum to \(O(\sum_{i<d}2^i/n)=O(1)\), so
\[
 \log_2 P_d=d\lambda-\tbinom d2+O(1)
 =\tfrac12\lambda(\lambda+1)+O(1).
\]
This also absorbs the cost of the premises and interval bounds.

Writing \(\|G\|_\infty\) for the largest absolute entry including the constant, a descent from \(s=|S|\ge2\) satisfies
\[
 \|H_j\|_\infty\le(s+1)\|G\|_\infty+2s+2.
\]
More precisely the variable entries of \(F\) are at most two, and the constant of \(F-j\) has magnitude at most \(|A|+w\le 3s/2\).
Thus \(\|H_j\|_\infty+3\le(s+1)(\|G\|_\infty+3)\).
The endpoint row before division has slack \((w+1)G-1\).
The finitely many operations at a singleton change the bound by at most a constant factor.
Thus \(P_d\) also bounds every magnitude up to a constant factor, giving the stated bit estimate.
The largest rule parameter is at most \(\max(2,n+1)\).
A dense encoding with fixed field widths, including parent indices, takes \(O((m+1)\log^2(n+2))\) bits per row.
The construction uses polynomial work per row in \(n\) and the entry width.
\end{proof}

Both estimates are sharp up to \(O(1)\) in the exponent or bit count for this particular construction on cubic graphs.
As above, let \(\lambda=\log_2 n\). Now \(w_v=2\) at every vertex, so each call on \(s\ge2\) vertices has
\(2\lfloor s/2\rfloor+1\ge s\) children.
At depth \(i\) every call has at least \(\lfloor n/2^i\rfloor\) vertices.
Consequently at depth \(a=\lfloor\lambda\rfloor\) there are at least
\[
 \prod_{i=0}^{a-1}\lfloor n/2^i\rfloor
 =2^{\lambda(\lambda+1)/2+O(1)}
\]
calls, by the same summable rounding estimate. Each produces at least one row.
Along the descent choosing \(j=w\) at every split, the first \(H_w\) has constant term at most \(-n\), since a cubic graph has even order.
Each later split multiplies its magnitude by at least the current set size and adds a nonnegative amount.
The same product therefore bounds the largest right-hand side from below.
An edge incident with the first left half starts with coefficient at least one and gains the same subsequent factors, so even a variable coefficient needs \(\Omega(\log^2 n)\) bits.

The interval bounds need not all remain in memory.
A depth-first traversal retains the parent row \(G\ge0\) and regenerates the lower bound on \(F\) at entry and the upper bound on return.
Summing one vertex at a time costs \(O(s)\) rows and a constant number of temporary lines at a split on \(s\) vertices.
At depth \(i<d\) the cost is \(O(P_{i+1})\), hence \(O(P_d)\) in total.
This gives the same length and bit estimates in \(O(\log(n+1))\) line space.

\part{The size of enumerative branching trees}

In the construction just given, each successive lower bound on \(F\) depends on its predecessor.
A branching proof can instead handle each integer value of \(F\) separately.
We first ask whether more ingenious choices of the linear forms can make such a tree polynomial in size.

At a node with path equalities \(Ax=b\), the current relaxation is
\(P\cap\{x:Ax=b\}\).
An empty relaxation closes the node.
Otherwise an \emph{enumerative} query chooses an integral linear form \(a\cdot x\) and a closed interval with rational endpoints containing its whole range on the relaxation.
Every integer \(j\) in the interval has a child with the additional equality \(a\cdot x=j\).
An interval without an integer makes the query node a leaf.
This is the model of Dadush and Tiwari~\cite[Definition~12]{dt}.
A nonempty relaxation is a compact rational polytope, so its exact range has rational endpoints. Pruning to this range cannot increase the number of nodes or leaves.
If \(a\) lies in the real row span of \(A\), the equalities fix \(a\cdot x\). An integral value lets us contract the query into its sole child. A nonintegral value gives a terminal test.

\begin{theorem}\label{thm:enum}
There is an explicit infinite family of simple cubic edge expanders for which, for every odd charge, the minimum number of nodes in an enumerative refutation of \(P\) is \(\exp(\Theta(\log^2 n))\).
The same estimate holds for the minimum number of leaves.
The query coefficients are unrestricted integers.
\end{theorem}

For the upper bound, enumerating \(\sum_e x_e\) determines the odd value of \(Z_V=2\sum_e x_e-\sum_v\chi_v\).
Given an odd value of \(Z_S\), a balanced split \(S=A\sqcup B\) and a query for \(Z_A\) determine \(Z_B\) by subtraction.
Here the constant of \(Z_A\) can be moved to the answers.
Exactly one half has odd value, so the search continues there.
At a singleton, enumerating at most three incident bits closes every remaining case by a clause or an inconsistent equality.
There are \(O(n)\) answers per query and \(O(\log n)\) levels.
In SP, at most two threshold tests first enforce the extreme integer bounds, closing the outer branches by LP infeasibility.
Binary search among the remaining integers gives depth \(O(\log^2 n)\).
An interval containing no integer lies strictly between consecutive integers, so one split closes both branches.
This is the bisection argument of \cite{sp,dt} in the notation of Part~I.

For the lower bound we need two features of the graph at once.
A few local changes of the edge bits must supply enough randomness for a Fourier estimate.
After we set aside the edges on which that estimate is too weak, a large part of the graph must still expand.

\section{Cubic expanders with local cycles}\label{sec:graph}

The vertices of our cubic graph lie on short rings.
Each edge leaving a ring has two companions going to the same neighboring ring.
The order of their endpoints matters both for small cuts and for local changes of parity-preserving assignments.

\subsection*{Three occurrences of each incident edge}

Our starting graph \(H\) is simple and connected, with maximum degree at most a fixed \(D\) and edge expansion \(h>0\), meaning that
\[
 |\delta W|\ge h\min\{|W|,|V(H)\setminus W|\}.
\]
For the explicit family we use the Margulis construction on \((\Z/r\Z)^2\) with the four maps
\[
 (x,y)\mapsto(x+2y+i,y),\qquad
 (x,y)\mapsto(x,y+2x+i),\qquad i=0,1,
\]
and their inverses.
Counting the maps with multiplicity gives a degree-eight multigraph. Its unnormalized adjacency operator has second eigenvalue at most \(5\sqrt{2}\) for every integer \(r\ge 2\), by the Gabber--Galil bound in Hoory, Linial, and Wigderson~\cite[Construction~8.1 and Theorem~8.2]{hlw}.
The Laplacian form of the centered indicator of \(W\) counts each crossing once, giving a boundary of size at least
\((8-5\sqrt{2})|W|(1-|W|/r^2)\).
Dropping loops and merging parallel edges loses at most a factor eight in the boundary.
Thus for \(r\ge2\) we can take \(D=8\) and \(h=(8-5\sqrt2)/16\) for the simple graph \(H\).

At each base vertex of degree \(d\), a cycle of length \(3d\) lists its incident edges in a fixed order repeated three times.
For definiteness, order neighbors by the key \(b^2+a\) if \(a<b\) and \(a^2+a+b\) otherwise, where \((a,b)\) are their least nonnegative residues.
The cycle positions are called ports.
For each base edge, the corresponding ports at the two ends are joined in each repetition.
This gives a bundle of three joining edges.
The resulting simple cubic graph \(G\) has \(n=6|E(H)|\).
The following properties hold with common constants also for the ring graph of any connected induced base subgraph of order at least two and expansion at least \(h/2\).

\medskip
\noindent\emph{Expansion.}
A cut of size \(b\) splitting \(p\) rings satisfies \(2p\le b\).
The base vertices whose rings are wholly on one specified side have base boundary at most \(b+Dp\).
The smaller of this set and its base complement has size at most \(2(b+Dp)/h\).
It follows that the smaller side of the ring cut has size at most \(3D\cdot 2(b+Dp)/h+3Dp\).
We fix a common positive lower bound \(h_*\) on edge expansion.

\medskip
\noindent\emph{Small cuts.}
A nontrivial cut that splits no ring crosses at least one entire bundle.
A cut of size at most two that splits a ring must split exactly one and cross no joining edge.
Every triple of ports for the same neighbor on that ring then has a common label.
The cyclic word of labels repeats three times, whereas a split with just two crossing edges would have exactly two transitions.
This proves that every nontrivial cut has size at least three.

\medskip
\noindent\emph{Two local returns.}
Every edge \(e\) belongs to two cycles meeting in precisely \(e\), within a bounded distance of it.
For a joining edge the other two bundle members give the returns, with disjoint arcs from the given port in the two directions on each ring.
For a ring edge from \(i\) to \(i+1\) (indices modulo \(3d\)), suppose first that \(d\ge2\).
One return goes through the neighboring ring at \(i\) to reach \(i+d\) and then back along the original ring to \(i+1\).
The other goes backwards from \(i\) to \(i+1-d\) and through the neighboring ring of \(i+1\) to end at \(i+1\).
The original-ring arcs are disjoint and these neighbors are distinct.
For \(d=1\), the triangle and a return through the neighboring ring give the two cycles.

\subsection*{Random assignments with prescribed defects}

A vertex is \emph{defective} if the incident parity differs from its charge, and \emph{healthy} otherwise.
For an odd set \(J\subseteq V\), let \(X_J\) be uniform on the Boolean solutions with parity vector \(\chi\oplus\ind_J\).
This is a nonempty coset of the binary cycle space, so toggling any cycle preserves the law.
The two local cycles through one incident edge use different second edges at the vertex.
Their toggles generate every even change of the incident triple.
For vertices farther apart than a fixed distance, the supports are disjoint, so simultaneous toggles act transitively on the product of the prescribed parity classes.
Invariance of the coset law makes the triples independent and uniform on their respective four states.
Greedy selection in a bounded-degree graph finds at least \(\eta s\) such vertices in any set of \(s\) vertices, for some fixed \(\eta>0\).

We write \(\T=\R/\Z\), \(\mathrm e(u)=\exp(2\pi i u)\), and
\[
 \|t\|^2=\sum_{e\in E}\dist(t_e,\Z)^2,\qquad
 \phi_J(t)=\E\,\mathrm e(t\cdot X_J),\qquad t\in\T^m.
\]
There is a constant \(\gamma>0\), independent of \(J\), such that
\begin{equation}\label{eq:decay}
 |\phi_J(t)|\le \exp(-\gamma\|2t\|^2).
\end{equation}
The factor two reflects the parity constraints.
Indeed, the alternating difference of a string \(x\) and its toggles on the two cycles \(C,C'\) through \(e\) is
\[
 x-x^C-x^{C'}+x^{C\sdiff C'}=2(2x_e-1)\mathbf e_e,
\]
where \(\mathbf e_e\) denotes a coordinate vector.
The corresponding four unit phases have alternating product \(\mathrm e(\pm 2t_e)\).
Its distance from one is at least \(4\dist(2t_e,\Z)\) and at most the sum of two pairwise distances by the triangle inequality.
At least one pair of phases is therefore separated by \(2\dist(2t_e,\Z)\) or more.
The squared modulus of the mean of the four phases is one minus \(1/16\) times the sum of the six squared pairwise distances.

Each local cycle pair meets only boundedly many other pairs, since the graph has bounded degree.
Thus a greedy coloring of the edges with a constant number of colors makes the pairs within each color disjoint in edge support.
Some color carries a constant fraction of \(\|2t\|^2\).
For fixed \(x\), independent fair toggles of both cycles in every pair of this color give an average whose modulus is the product of the individual moduli.
The preceding estimate and \(1-u\le e^{-u}\) give \eqref{eq:decay} on averaging over \(x=X_J\), with \(\gamma=1/(8c_0)\) for \(c_0\) colors.

\subsection*{Retaining expansion after deleting exceptional edges}

An exceptional set \(F\) of \(o(n)\) edges may meet many of the cycles we would like to use.
We will work on a smaller graph \(G'\) whose edges are represented by disjoint paths avoiding \(F\).
First the base vertices whose rings touch an endpoint of an edge in \(F\) are removed.
If this initial deletion has size \(b_0\), then \(b_0\le2|F|\).
From the remaining base graph we repeatedly remove a nonempty set of at most half the current order with boundary less than \(h/2\) times its size, as long as such a set exists.

For the cumulative deletion \(W\), the original boundary is at most \(Db_0+(h/2)|W|\).
As long as \(|W|\le |V(H)|/2\), expansion gives \(|W|\le2Db_0/h\).
At a first crossing of half, the rule on the size of a deletion would give \(|W|\le |V(H)|/2+o(n)\).
Expansion applied to the complement would then contradict the same boundary upper bound, since \(|V(H)|=\Theta(n)\).
The retained induced graph \(H'\) is therefore connected, has expansion at least \(h/2\), and loses only \(O(|F|)\) base vertices.

On a retained ring, suppressing the ports for base edges outside \(H'\) replaces the intervening arcs by edges.
This gives precisely the ring graph \(G'\) of \(H'\), with its vertices identified with the unsuppressed ports of \(G\).
Its edges correspond in \(G\) to pairwise edge-disjoint paths of length at most \(3D\) avoiding \(F\), with disjoint interiors.
Both the number of vertices outside \(V(G')\) and the number of original edges outside the paths are \(O(|F|)\).
In particular the expansion and minimum-cut bounds just proved apply to \(G'\).

\section{How many parities can equalities record?}\label{sec:packing}

By \eqref{eq:decay} the only appreciable frequencies are close to half-integers on most edges.
Different frequencies might have different exceptional edges and unrelated choices of half-integers.
We need uniform control of both kinds of variation, including for equalities whose coefficients have arbitrarily many bits.

Throughout the lower bounds, \(n\) is sufficiently large and we fix
\[
 L=\log n,\qquad T=10^{-4}L^2,\qquad
 \varepsilon=n^{-1/20},\qquad R=\sqrt{10T/\gamma}.
\]
For an integer path matrix \(A\) with \(r\) rows define
\[
 \HH_A=\{A^\top\theta\bmod1:\theta\in\T^r\},
 \qquad I(A)=\int_{\HH_A}\exp(-\gamma\|2t\|^2)\,dt .
\]
The measure is the pushforward of uniform torus measure.
It is translation invariant on \(\HH_A\), and every positive integer multiple of a uniform point is again uniform.
Adding rows enlarges the subgroup.
Fourier inversion of the integer equality gives
\[
 \Pr[AX_J=b]
 =\int_{\T^r}\mathrm e(-\theta\cdot b)\phi_J(A^\top\theta)\,d\theta
 \le I(A).
\]
Our interest is in matrices for which
\begin{equation}\label{eq:large}
 I(A)\ge e^{-3T}.
\end{equation}
A frequency \(t\in\HH_A\) is called \emph{relevant} if \(\|2t\|\le R\).
All other frequencies have \(|\phi_J(t)|\le e^{-10T}\) by our choice of \(R\).
The exponents in the argument separate three quantities. We will rule out trees of size \(e^T\), retain mass at least \(e^{-2T}\) on a selected path, and allow errors of order \(e^{-8T}\) when changing the defect distribution.

\subsection*{A covering bound and its two consequences}

Projection onto any \(\rank(A)\) linearly independent columns gives independent uniform circle coordinates.
The real map onto those coordinates is surjective, and reduction modulo one preserves surjectivity.
Consequently \(I(A)\le c^{\rank(A)}\) with
\[
 c=\int_0^1\exp\bigl(-\gamma\dist(2u,\Z)^2\bigr)\,du<1.
\]
Thus \eqref{eq:large} implies \(\rank(A)=O(T)\).
It also gives measure at least \(e^{-3T}-e^{-10T}\ge e^{-4T}\) to the ball \(\|t\|\le R\) in the subgroup, by invariance under doubling.
Disjoint translates of this ball show that a set with pairwise distances greater than \(2R\) has at most \(e^{4T}\) points.
A maximal such set yields a cover by balls of radius \(2R\).

\medskip
\noindent\emph{Successive new coordinates.}
For \(M=\lceil C_0T\rceil\), with \(C_0\) sufficiently large, there cannot be elements \(u_1,\ldots,u_M\in\HH_A\) and coordinates \(e_i\) satisfying
\begin{equation}\label{eq:newcoord}
 \dist(u_i(e_i),\Z)\ge\tfrac14,\qquad
 \dist(u_j(e_i),\Z)\le\frac{1}{100M}\quad(j<i).
\end{equation}
Indeed, for independent fair bits \(\xi_i\), the sum \(\sum_i\xi_i u_i\) belongs to the subgroup.
For a fixed center of the cover, exposing the bits in reverse order gives at least one choice at step \(i\) that puts coordinate \(e_i\) at distance at least \(1/8\) from that center.
The still unexposed increments can change that coordinate by at most \(1/100\).
The coordinates are distinct by \eqref{eq:newcoord}.
The number of successes stochastically dominates a binomial variable with parameters \(M,1/2\), since at every step one can designate a successful outcome of the fresh fair bit.
Except with probability \(e^{-M/16}\), at least \(M/4\) coordinates end at distance greater than \(1/10\).
For \(M/400>4R^2\) and \(M/16>4T\), the union bound would put the probability of lying anywhere in the cover below one, a contradiction.
Only a cover of the possible binary sums was needed in this argument.

\medskip
\noindent\emph{Independent binary patterns.}
For every relevant \(t\) there is a lift \(\widetilde t\) in the real row span of \(A\).
Rounding \(2\widetilde t\) to the nearest integers, with a translation-invariant tie rule, gives
\[
 2\widetilde t=z(t)+\rho(t),\qquad z(t)\in\Z^m,\qquad
 |\rho_e(t)|\le\tfrac12,\qquad \|\rho(t)\|_2\le R.
\]
The binary word \(s(t)=z(t)\bmod 2\) is independent of the choice of lift.
Suppose \(k\le L\) relevant frequencies have the property that every nonempty binary sum of their words has Hamming weight at least \(n^{1/3}\).
We claim that \(k<L/100\).

Let \(Q\) be the largest power of two at most \(n^{1/10}\).
The points we pack in \(\HH_A\) have the form
\[
 \frac{2}{Q}\sum_{i=1}^k c_i\widetilde t_i\bmod1,
 \qquad c_i\in\{0,\ldots,\lfloor Q/(2L)\rfloor\}.
\]
Membership follows from the real row span.
Dividing arbitrary representatives in the torus would not justify it.
The short range of multipliers ensures that their sum after scaling by \(2/Q\) is at most one. This will allow us to use the same points inside a parameter box in Part~III.
For two distinct lists factor out the largest common power of two, writing \(c_i-c_i'=2^h b_i\) with at least one \(b_i\) odd.
Then \(2^h<Q\), and \(\sum_i b_i z(t_i)\) is odd in at least \(n^{1/3}\) coordinates.
On those coordinates the integer part multiplied by \(2^h/Q\) has distance at least \(1/Q\) from \(\Z\).
The residual difference has Euclidean norm at most \(kR/(2L)\le R/2\).
Hence the separation is at least \(n^{1/6}/Q-R/2>2R\).
There are at least \((Q/(2L))^k\) points. The packing bound gives
\[
 k\bigl(L/10-\log(4L)\bigr)\le k\log(Q/(2L))\le4T,
\]
which implies \(k<L/100\) for large \(n\).
The same calculation applies to any collection of earlier lifts lying in the current row span.

\subsection*{A single exceptional edge set}

The preceding separation argument allows a small Hamming error.
To delete the errors for all frequencies at once we also need the bound on successive new coordinates.

\Needspace{8\baselineskip}
\begin{lemma}\label{lem:uniform}
If \(A\) satisfies \eqref{eq:large}, there is a set \(F\) of at most \(n^{2/5}\) edges such that on \(E\setminus F\) the following hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.3em,itemsep=1pt,topsep=3pt]
 \item Every relevant \(t\) has \(|\rho_e(t)|\le\varepsilon\) on every remaining edge.
 \item The restrictions of all the words \(s(t)\) for relevant \(t\) lie in one binary subspace of dimension at most \(L/100\).
\end{enumerate}
\end{lemma}

\begin{proof}
Amplifying a large residual at each fresh edge would produce the forbidden sequence in \eqref{eq:newcoord}.
If \(|\rho_e(t)|>\varepsilon\) at an unmarked edge for a relevant \(t\), the least positive integer \(a\) with \(a|\rho_e(t)|\ge1/4\) is at most \(2/\varepsilon\).
In fact \(a|\rho_e(t)|\le1/2\), by minimality if \(a>1\) and by rounding otherwise.
Thus \(u=2at\) has distance at least \(1/4\) from integers there.
Marking all coordinates with \(|\rho_f(t)|>\varepsilon/(300M)\) costs at most \(R^2(300M/\varepsilon)^2\) edges.
At any subsequently chosen coordinate the old \(u\) has distance at most \(1/(100M)\) from integers.
By \eqref{eq:newcoord} this stage stops in fewer than \(M\) choices, with \(O(M^3R^2/\varepsilon^2)\) edges marked.

For the second assertion, we greedily select words on the \emph{full} edge set at distance at least \(n^{1/3}\) from the span of their predecessors.
A first prefix of length \(\lceil L/100\rceil\) would violate the binary separation bound, by considering the last term of each nonempty sum.
Every word therefore differs from a sum of selected words on fewer than \(n^{1/3}\) edges.

For any such difference with a fresh nonzero coordinate, we mark its entire support.
If the sum used the index set \(B'\), the associated torus element is
\[
 u=t-\sum_{i\in B'}t_i .
\]
Off the first marked set its coordinates differ from the corresponding binary differences divided by two, modulo one, by at most \((1+L)\varepsilon\).
At the new coordinate the distance from integers exceeds \(1/4\).
At all later fresh coordinates it is at most \(1/(100M)\) for sufficiently large \(n\).
Once more \eqref{eq:newcoord} stops the process before \(M\) choices.
The union of marks has size at most
\[
 O(M^3R^2/\varepsilon^2)+Mn^{1/3}<n^{2/5}.
\]
Outside it each word is exactly the indicated binary sum.
\end{proof}

\section{The cuts near a relevant frequency}\label{sec:cuts}

The cycle space is orthogonal over \(\F_2\) to the cut space.
Consequently only cuts survive when a Boolean Fourier expansion is averaged over a parity coset.
The issue is that there are exponentially many cuts.
We bound the total contribution of those far from the binary word of a frequency before deciding which cut labels to remember.

For the current \(A\), Lemma~\ref{lem:uniform} and Section~\ref{sec:graph} give the graph \(G'\) and its paths.
For a relevant \(t\), summing the bits of \(s(t)\) modulo two along each path gives a word \(s'\) on \(E(G')\).
These paths avoid \(F\), so linearity gives at most \(2^{L/100}\) distinct words \(s'\).
We identify binary words with their supports.
Either vertex set defining a cut is called a \emph{shore}.

\subsection*{Summing the distant cuts}

Suppose that nonnegative weights on \(E(G')\) satisfy
\[
 \max_e w_e\le C_1\varepsilon,\qquad \sum_e w_e^2\le C_2 T
\]
for fixed \(C_1,C_2\).
For a constant \(C_3\) independent of \(s'\) and \(n\), we have
\begin{equation}\label{eq:cutsum}
 \sum_{S\subseteq V(G')}\ \prod_{e\in\delta S\sdiff s'} w_e^{2/3}
 \le 2\exp(C_3T).
\end{equation}
The exponent \(2/3\) allows us to exploit a minimum cut of three with only a square-sum bound on the weights.

Indeed, for \(v_e=w_e^{2/3}\le1\) the Boolean Fourier coefficients of
\(y\mapsto\prod_{e:\,y_e=1}v_e\) are nonnegative, since each one-bit coefficient is \((1\pm v_e)/2\).
Summation over the cut space retains just its orthogonal characters, and translation by \(s'\) can only change their signs.
The sum is therefore greatest for \(s'=0\).
Each cut is counted twice because \(G'\) is connected.

For this unshifted sum the smaller shore is a disjoint union of connected components with disjoint boundaries.
Dropping compatibility conditions on collections of components and applying \(1+u\le e^u\) bounds the sum by twice the exponential of
\[
 \sum_{\substack{W\subseteq V(G')\text{ connected}\\1\le |W|\le |V(G')|/2}}
 \ \prod_{e\in\delta W}v_e .
\]
If \(|W|=j\) and \(b=|\delta W|\), then \(b\ge\max(3,h_*j)\).
The geometric mean of the \(v_e\) on the boundary is at most \(\max v\), and its cube is at most the arithmetic mean of the \(w_e^2\).
It follows that
\[
 \prod_{e\in\delta W}v_e
 \le (\max v)^{b-3}\,\frac{1}{b}\sum_{e\in\delta W} w_e^2 .
\]
For a prescribed boundary edge at most \(2\cdot3^{2(j-1)}\) connected sets of size \(j\) occur, by walking a spanning tree from the endpoint inside the set.
Summing first over the boundary edge costs \(\sum_e w_e^2\).
Sizes \(j\le6/h_*\) contribute a bounded factor.
For larger \(j\), \(b-3\ge h_*j/2\), so the remaining series is bounded by a geometric series with ratio \(9(\max v)^{h_*/2}<1/2\) for large \(n\).
This proves \eqref{eq:cutsum}, with the all-zero case following directly and empty products equal to one.

Each projected frequency sums at most \(3D\) signed edge frequencies along a path, and the paths are edge-disjoint.
This leads us to take \(C_1=3\pi D\) and \(C_2=30\pi^2 D/\gamma\).
After fixing \(C_3\) for these constants, we choose a sufficiently large fixed \(C_4\) and put
\[
 K=\lceil C_4T/L\rceil,\qquad q=\lceil 2K/h_*\rceil.
\]
Returning to the original weights leaves a factor \(w_e^{1/3}\) per mismatch.
Consequently
\begin{equation}\label{eq:tail}
 \sum_{\substack{S\subseteq V(G')\\|\delta S\sdiff s'|>K}}
 \ \prod_{e\in\delta S\sdiff s'}w_e
 \le 2\exp(C_3T)(C_1\varepsilon)^{K/3}\le e^{-10T}.
\end{equation}
Indeed \(\log(C_1\varepsilon)\le-L/21\) for large \(n\), so \(C_4>63(C_3+11)\) suffices.
In particular \(q=O(L)=o(T)\).

\subsection*{One shore per word}

Among the projected words \(s'\) realized by relevant frequencies, we consider those within Hamming distance \(K\) of a cut.
For each we record a shore \(S_0\) with \(|\delta S_0\sdiff s'|\le K\) and a witnessing relevant frequency \(t\) giving \(s'\).
Any other such shore \(S\) satisfies \(|\delta(S\sdiff S_0)|\le2K\).
By expansion, \(S\) differs from \(S_0\) or its complement on at most \(q\) vertices of \(G'\).

We will compare these shores between different graphs \(G'\), so each recorded label must also define a cut on the original graph.
Along a path representing an edge of \(G'\), the initial vertex label and the bits \(s(t)\) determine all subsequent labels if we change label precisely at a one.
The two endpoint labels agree with this prescription except on at most \(K\) paths, on each of which one mismatch suffices.
The interiors are disjoint. Arbitrary labels on vertices outside the paths finish the extension \(\overline S_0\) to \(G\), with
\[
 |\delta_G\overline S_0\sdiff s(t)|\le K+O(n^{2/5}).
\]
Only its labels at unsuppressed vertices will be used within the current graph.

\section{How defect locations affect the mass of an equality event}\label{sec:comparison}

If every defect lies on one side of each recorded cut, the parity on a nearby cut can still differ because of the \(q\) exceptional vertices.
For example, suppose a shore \(S\) meets a pool of \(u\ge3\) vertices just at the charged vertex \(v\) of the introduction.
For one uniform defect the factor \((-1)^{|J\cap S|}\) has mean \(1-2/u\).
Three distinct uniform defects give \(1-6/u\).
The combination
\[
 \tfrac32(1-2/u)-\tfrac12(1-6/u)=1
\]
recovers the sign for no defects, even though no Boolean assignment has that parity vector.
The same idea removes the dependence on as many as \(q\) exceptional vertices.
For \(\mathcal D=\{1,3,\ldots,2q+1\}\) define
\[
 \lambda_d=\prod_{\substack{a\in\mathcal D\\a\ne d}}\frac{a}{a-d},
 \qquad
 B=\sum_{d\in\mathcal D}|\lambda_d|.
\]
For \(U\subseteq V\) with \(|U|\ge 2q+1\), our signed law \(\nu_U\) is given on test functions \(g\) by
\[
 \E_{\nu_U}g=\sum_{d\in\mathcal D}\lambda_d
 \binom{|U|}{d}^{-1}
 \sum_{\substack{J\subseteq U\\|J|=d}}\E g(X_J).
\]
The \(\lambda_d\) are the Lagrange weights for evaluation at zero on polynomials of degree at most \(q\).
In particular the signed law has mass one and total variation at most \(B\). Its mass on an event can be negative.
The product gives \(B\le(q+1)(2q+1)^q\) directly. In fact
\[
 B=\sum_{h=0}^q 2^{-h}\binom{2h}{h}\le 2^q=e^{o(T)}.
\]
To see this, the sign of \(\lambda_{2i+1}\) is \((-1)^i\).
The polynomial \(\sum_{h=0}^q(-2)^h\binom{u}{h}\) takes the value \((-1)^i\) at each \(u=i\) for \(0\le i\le q\).
Its value at \(u=-1/2\), corresponding to \(d=2u+1=0\), is therefore \(B\).
Substitution gives the sum, and \(\binom{2h}{h}/4^h\) decreases from \(1/2\) for \(h\ge1\).

For a uniform \(d\)-subset \(J\) of \(U\), if \(s=|S\cap U|\le q\), expanding
\(\prod_{v\in S\cap U}(1-2\ind_{\{v\in J\}})\) gives
\[
 \E(-1)^{|S\cap J|}
 =\sum_{j=0}^s\binom{s}{j}(-2)^j
 \frac{d(d-1)\cdots(d-j+1)}{|U|(|U|-1)\cdots(|U|-j+1)}.
\]
The ratio for \(j=0\) is one.
Evaluation at zero thus gives signed average \(1\).
When \(|U\setminus S|\le q\) the signed average is \(-1\), because all the interpolation nodes are odd.

Once \(A\) satisfies \eqref{eq:large}, fix \(F\), the paths of \(G'\) and the recorded shores as above.
These choices work for every subsequent pool \(U\) and right-hand side \(b\) in the following estimate.

\begin{lemma}\label{lem:compare}
Suppose \eqref{eq:large} holds and \(U\subseteq V(G')\) is monochromatic for each recorded shore, meaning that the shore either contains \(U\) or misses it.
For any \(U_1,U_2\subseteq U\) of sizes at least \(2q+1\), and every integral right-hand side \(b\),
\begin{equation}\label{eq:compare}
 \bigl|\nu_{U_1}(Ax=b)-\nu_{U_2}(Ax=b)\bigr|\le e^{-8T}.
\end{equation}
\end{lemma}

\begin{proof}
We compare characteristic functions before integrating over the parameter \(\theta\).
At an irrelevant \(t\), \eqref{eq:decay} bounds each unsigned characteristic function by \(e^{-10T}\).
For a relevant \(t\) the first issue is that the binary words are controlled only on the paths representing \(G'\).

The bits outside the paths have the same joint law for every allowed \(J\).
Indeed, pair the vertices of the even set \(J\sdiff J'\) by paths in the connected graph \(G'\) and lift the paths to \(G\).
Toggling their symmetric difference bijects the two cosets while preserving every exterior bit, even when the paths overlap.
Condition on an exterior value in the common support.
Each suppressed vertex lies outside the defect pool and has two unfixed incident bits. Its parity equation makes one equal to the other or to its complement, independently of \(J\).
Reading one reference bit per path thus maps the fiber bijectively onto the solutions on \(G'\) of parity \(\beta\oplus\ind_J\), with \(\beta\) determined by the exterior and the original charges.
The conditional law is uniform on this coset.

The conditional character is a fixed unit phase, independent of \(J\), times a character with frequencies \(t'_e\) given by signed sums along the paths.
The signs disappear on half-integers modulo one. Each residual \(\eta_e\) is half the signed sum of the original residuals on its path.
Edge-disjointness, the length bound \(3D\) and Cauchy--Schwarz give
\[
 t'_e=s'_e/2+\eta_e\bmod1,\qquad
 |\eta_e|\le3D\varepsilon,\qquad \sum_e\eta_e^2\le3D R^2.
\]
In the Boolean Fourier expansion of \(\mathrm e(t'\cdot x)\), the coefficient of the character \((-1)^{y\cdot x}\) is
\[
 c_y=\prod_e\frac{1+(-1)^{y_e}\mathrm e(t'_e)}{2},
 \qquad |c_y|\le\prod_{e\in y\sdiff s'}w_e,\qquad
 w_e=|\sin(\pi\eta_e)|.
\]
Thus \eqref{eq:cutsum} and \eqref{eq:tail} apply with \(C_1=3\pi D\) and \(C_2=30\pi^2D/\gamma\).

A character with word \(y\) averages to zero unless \(y\) lies in the row space of the binary incidence matrix, since otherwise some cycle toggle reverses its sign.
This row space consists precisely of the cuts.
For \(y=\delta S\) its average is \((-1)^{\beta(S)+|S\cap J|}\), where \(\beta(S)=\sum_{v\in S}\beta_v\).
Each cut is counted once. Its two shores give the same sign since the modified charge is feasible.

\Needspace{10\baselineskip}
For every cut within distance \(K\) of \(s'\), its shore agrees up to \(q\) exceptions with the recorded shore or its complement.
Consequently either \(|S\cap U_i|\le q\) for both \(i=1,2\), or \(|U_i\setminus S|\le q\) for both.
The interpolation identity makes the two signed contributions identical.
If no such cut exists, the entire sum is a tail.
In either case \eqref{eq:tail} bounds the difference from the remaining cuts by \(2B e^{-10T}\).
The exterior law and phase are common, so this proves the pointwise estimate
\[
 \bigl|\E_{\nu_{U_1}}\mathrm e(t\cdot x)-
       \E_{\nu_{U_2}}\mathrm e(t\cdot x)\bigr|\le 2B e^{-10T}.
\]
It holds also at irrelevant frequencies.
Integration at \(t=A^\top\theta\) against the unit phase \(\mathrm e(-\theta\cdot b)\) proves \eqref{eq:compare}.
\end{proof}

\section{Retaining vertices along an adaptive path}\label{sec:adaptive}

Lemma~\ref{lem:compare} applies to every sufficiently large subset of the current monochromatic set.
If we paid for a new partition at every query, however, the set could soon be empty.
Instead we count only cuts that remain far from the binary span of all the cuts for which we have already paid.

Consider a nested sequence of matrices satisfying \eqref{eq:large}, each new row increasing rank.
There are \(O(T)\) stages by Section~\ref{sec:packing}.
Initially all vertices are available and the list of cuts is empty.
At a stage we discard vertices outside the new \(V(G')\) and consider the extended recorded shores one at a time.
Distances in this paragraph are on the original edge set.

If a cut has Hamming distance at least \(n^{2/3}\) from the span of the listed cut words, we append it together with its witnessing lift and retain the larger of the two classes of available vertices.
Otherwise some binary sum of listed cuts differs from it on fewer than \(n^{2/3}\) edges.
Taking the symmetric difference of the corresponding shores realizes that sum as a cut.
Expansion in \(G\) shows that the new shore agrees with this symmetric difference or its complement except on at most \(n^{2/3}/h_*\) vertices.
Discarding these exceptions makes the new shore constant on the available vertices, because every previous listed shore is constant there.

Fewer than \(L/100\) cuts can be appended over the entire path.
For a first prefix reaching \(\lceil L/100\rceil\), every nonempty sum of the listed cuts has weight at least \(n^{2/3}\) by the last term added in that sum.
Replacing the cuts by the words of their witnessing frequencies changes at most
\(O(L)(K+O(n^{2/5}))\) positions.
Every nonempty sum of those words therefore has weight at least \(n^{1/3}\).
All their original lifts are in the current row span, contradicting the binary separation bound of Section~\ref{sec:packing}.

There are at most \(O(T)2^{L/100}\) shores in total.
Even allowing an additional \(O(T)\) vertices to be discarded per stage, the number left is at least
\[
 \frac{n}{2^{L/100}}-
 O(T)\left(n^{2/5}+2^{L/100}n^{2/3}/h_*+T\right)>n^{9/10}.
\]
The choices require only past and current data.
Since the available sets are nested, \eqref{eq:compare} remains valid for later subsets at every earlier stage.

\section{Answers outside the linear programming range}\label{sec:lp}

At the charged vertex in the introduction the answer zero has no child.
We now bound the mass lost this way by discarding a few possible defect locations, as allowed in Section~\ref{sec:adaptive}.

\Needspace{15\baselineskip}
\begin{lemma}\label{lem:lp}
For fixed \(Ax=b\), if the current relaxation is empty, there is a set of \(O(T)\) vertices such that for every odd \(J\) of size at most \(2q+1\) avoiding it,
\[
 \Pr[AX_J=b]\le e^{-10T}.
\]
If the relaxation is nonempty and the next query is \(a\cdot x\), there is a set of \(O(T)\) vertices such that for each such \(J\),
\[
 \Pr[AX_J=b,\ a\cdot X_J\notin[\alpha,\omega]]\le 2e^{-10T},
\]
where \([\alpha,\omega]\) is the exact LP range of \(a\cdot x\).
The empty-relaxation assertion holds also with path inequalities, with the event that all path constraints hold.
\end{lemma}

\begin{proof}
Inconsistent path equalities alone give the first bound immediately.
Otherwise Farkas' lemma gives a certificate when the relaxation is empty. The equality multipliers are unrestricted, and their terms vanish on \(Ax=b\).
Any path inequalities contribute nonnegative slack on the event that they hold. Thus the box and clause slacks, with nonnegative multipliers, must have negative sum there. A certificate using only path rows makes the event impossible.
For a nonempty relaxation compactness gives both extrema.
On the equality subspace, LP duality expresses the optimal slacks \(a\cdot x-\alpha\) and \(\omega-a\cdot x\) as nonnegative combinations of box and clause slacks, possibly with a nonnegative constant.
Fix these certificates before choosing \(J\). The event in each assertion forces one of the indicated combinations to be negative.

For one combination let \(m_v\) be the largest clause multiplier at \(v\).
At a healthy vertex a specified forbidden triple has slack two with probability \(1/4\), since its opposite is legal. The other three legal triples have slack zero.
At a defective vertex at most one clause slack is negative, with value \(-1\).
Box slacks are always nonnegative on the Boolean cube.

For this certificate discard the \(\lceil C_5 T\rceil\) vertices with largest \(m_v\), breaking ties arbitrarily.
Suppose \(J\) avoids them. Let \(w\) be the maximum of \(m_v\) over the remaining vertices.
If \(w=0\), negativity is impossible. Otherwise the defective vertices contribute at least \(-(2q+1)w\).

Among the discarded vertices, which are healthy, select at least \(\eta\lceil C_5T\rceil\) at the separation distance of Section~\ref{sec:graph}.
At each selected vertex fix a clause attaining \(m_v\). Under the original law of \(X_J\) these clauses independently have slack two with probability \(1/4\).
The number \(Y\) of successes is binomial with mean at least \(\eta\lceil C_5T\rceil/4\).
Each success contributes at least \(2w\), so negativity forces \(2Y<2q+1\).
Since \(q=o(T)\), this puts \(Y\) below half its mean for large \(n\).
The binomial lower-tail probability is at most \(\exp(-\eta C_5 T/32)\le e^{-10T}\) for \(C_5\ge320/\eta\).
We have bounded a necessary event without conditioning on the path.
For a range, the union of the two exceptional sets handles both endpoints.
\end{proof}

\section{A path through an enumerative tree}\label{sec:enum}

The two estimates have different roles.
Lemma~\ref{lem:compare} allows the pool of defects to shrink at a known matrix.
Lemma~\ref{lem:lp} controls missing branches after that shrinkage.
Their order of application matters, since we do not yet know that the next matrix satisfies \eqref{eq:large}.

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:enum}]
Suppose that after pruning and contracting as above the tree has at most \(e^T\) nodes.
At a selected node with \(s\) nodes in its subtree we require that the current matrix satisfy \eqref{eq:large}, that its shores have been processed as in Section~\ref{sec:adaptive}, and that the available set \(U\) satisfy
\begin{equation}\label{eq:enum-inv}
 p=\nu_U(Ax=b)\ge s e^{-2T}.
\end{equation}
At the root the sole relevant frequency is zero, the empty shore suffices, and \(p=1\).
By \eqref{eq:compare} any further restriction of the pool to at least \(2q+1\) vertices changes the present event mass by at most \(e^{-8T}\).

If the LP is empty, discard the exceptional vertices of Lemma~\ref{lem:lp}.
Transferring to this smaller pool gives \(p\le e^{-8T}+B e^{-10T}<e^{-2T}\), contradicting \eqref{eq:enum-inv}.
Otherwise discard the exceptions for the next query, leaving \(U_0\).
Each coset contributing to \(\nu_{U_0}\) assigns probability at most \(2e^{-10T}\) to the path event with an answer outside the LP range.
Thus the omitted signed mass has absolute value at most \(2B e^{-10T}\).
Every remaining integer answer has a child, so the sum of child masses under \(\nu_{U_0}\) is at least
\begin{equation}\label{eq:childsum}
 s e^{-2T}-e^{-8T}-2B e^{-10T}.
\end{equation}
This is positive, ruling out a terminal test with no child.
A dependent query with an integral implied value was contracted, so the next row increases rank.

Every child has the same extended matrix \(A'\).
As there are at most \(s-1\) children, \eqref{eq:childsum} gives some child of mass at least \(e^{-2T}/2\).
Each child mass has absolute value at most \(B I(A')\), by Fourier inversion on each coset.
Since \(B=e^{o(T)}\), this proves \eqref{eq:large} for \(A'\).
This first choice of a child certifies the matrix \(A'\). We still have to choose a subtree in which to continue.

Processing the shores of \(A'\) starting from \(U_0\) now leaves a set \(U'\) still avoiding the parent LP exceptions.
The comparison \eqref{eq:compare} for the \emph{parent} event applies directly from \(U\) to \(U'\).
Together with Lemma~\ref{lem:lp} it gives \eqref{eq:childsum} again, with all child masses evaluated under \(\nu_{U'}\).
This lower bound exceeds \((s-1)e^{-2T}\).
If each child of subtree size \(s_i\) had mass less than \(s_i e^{-2T}\), their sum would be less than \((s-1)e^{-2T}\).
Thus some child satisfies \eqref{eq:enum-inv} with its own subtree size and \(U'\).
This child can differ from the first one. Only the parent event had to be compared across pools.

This descent cannot terminate in a finite tree, proving the node lower bound.
On a contracted path there are at most \(m\) independent queries and possibly one terminal test.
Hence the number of nodes is at most \(m+2\) times the number of leaves.
Pruning and contraction never increased the leaf count, and \(\log(m+2)=o(T)\) absorbs the polynomial factor.
\end{proof}

\part{Threshold queries and Cutting Planes}

An SP query with \(a\in\Z^m\) and \(b\in\Z\) has two children,
\[
 a\cdot x\ge b\qquad\text{and}\qquad a\cdot x\le b-1.
\]
These halfspaces cover the Boolean cube and omit the open strip \(b-1<a\cdot x<b\) in the real relaxation.
Every leaf must have empty real intersection of \(P\) with its path inequalities.
By Farkas' lemma this is equivalent to the existence of a nonnegative linear combination of the leaf constraints certifying infeasibility.
Depth is the maximum number of queries on a path.
A single threshold answer may retain a long interval of integers.
Summing the cost of a separate child for each value would charge one SP query many times. This is why the enumerative lower bound alone gives no such depth estimate.

\begin{theorem}\label{thm:sp}
On the cubic expanders of Theorem~\ref{thm:enum}, every odd-charge Tseitin formula requires SP depth
\[
 \Omega\!\left(\frac{\log^2 n}{\log\log n}\right)
\]
with no bound on the integer coefficients or thresholds.
\end{theorem}

\begin{corollary}\label{cor:cp}
On the same graphs and for every odd charge, any tree-like CP refutation with the elementary rules of Part~I has at least \(\exp(\Omega(\log^2 n/\log\log n))\) line occurrences.
Any DAG-like CP refutation of length \(s\) in line space \(\ell\) satisfies
\[
 \ell\log(s+1)=\Omega\!\left(\frac{\log^2 n}{\log\log n}\right).
\]
Both statements allow unrestricted integer coefficients.
\end{corollary}

We decompose each threshold according to sign and distance from its boundary.
It will cost only \(O(\log\log n)\) in the logarithm of the mass per query to follow a single distance scale.
Two facts make this possible. Concentration near the threshold limits how many coarser scales can occur, and the frequency domains at these scales can be examined in a nested order.

\section{How many distance scales can a threshold see?}\label{sec:scales}

For the query above write \(z(x)=a\cdot x-b+1/2\).
The half-unit shift gives \(|z(x)|\ge1/2\) on Boolean inputs.
Let \(j_0\) be the smallest integer for which some odd \(J\), \(|J|\le 2q+1\), satisfies
\[
 \Pr[|z(X_J)|\le r]\ge e^{-12T},\qquad r=2^{j_0+1}.
\]
A singleton defect gives a nonempty coset, and a sufficiently large radius covers its finite support.
No radius below \(1/2\) works, so \(j_0\) exists and \(j_0\ge-2\).
By minimality, \(\Pr[|z(X_J)|\le 2^{j_0}]<e^{-12T}\) for \emph{every} eligible \(J\).
The one law witnessing concentration at radius \(r\) will constrain all Boolean values, including those outside its support.

\begin{lemma}\label{lem:scales}
There are \(O(L^3)\) integers \(j\ge j_0\) for which some \(x\in\{0,1\}^m\) satisfies
\(2^{j-1}\le |z(x)|\le2^{j+1}\).
\end{lemma}

\begin{proof}
Concentration limits how many coefficients can have widely separated subset sums.
A maximal such family then approximates the remaining coefficients and controls the occupied scales.
More precisely, a maximal set \(E_0\subseteq E\) satisfying
\[
 \left|\sum_{e\in E_0}\epsilon_e a_e\right|>r
 \quad\text{for every nonzero }(\epsilon_e)_{e\in E_0}\in\{-1,0,1\}^{E_0}
\]
has size \(p=O(T)\).
To prove this, first note that for a sufficiently small constant \(\alpha\in(0,1/2)\),
\[
 e^{-\gamma\dist(u,\Z)^2}\le1-\alpha+\alpha\cos(2\pi u)
 \quad(u\in\R).
\]
Indeed, the ratio of \(1-e^{-\gamma t^2}\) to \(1-\cos(2\pi t)\) on \(0<t\le 1/2\) extends continuously to \(\gamma/(2\pi^2)\) at zero and has a positive minimum.
For the witnessing \(J\), inequality \eqref{eq:decay} bounds the modulus of the characteristic function of \(z(X_J)\) at \(t\) by
\[
 \prod_{e\in E_0}\bigl(1-\alpha+\alpha\cos(4\pi a_e t)\bigr).
\]
The offset has modulus-one phase, and factors outside \(E_0\) can be discarded.

With the Fourier convention \(\widehat g(\xi)=\int_{\R}g(t)\mathrm e(-\xi t)\,dt\), the nonnegative Fej\'er kernel
\[
 K_r(t)=2r\left(\frac{\sin(2\pi r t)}{2\pi r t}\right)^2,\qquad
 \widehat K_r(\xi)=\bigl(1-|\xi|/(2r)\bigr)_+
\]
has the displayed transform by convolution of two intervals.
The transform is even and at least \(1/2\) on \([-r,r]\). Thus
\[
 \tfrac12 e^{-12T}\le \E\widehat K_r(z(X_J))
 =\int_{\R} K_r(t)\,\E\mathrm e(tz(X_J))\,dt
 \le\int_{\R} K_r(t)\left|\E\mathrm e(tz(X_J))\right|\,dt .
\]
In the product bound every term other than the choice of all constant factors has frequency \(2\sum_{e\in E_0}\epsilon_e a_e\) of magnitude greater than \(2r\).
Thus the integral of the bound is exactly \((1-\alpha)^p\).
Hence \(p\le(12T+\log 2)/[-\log(1-\alpha)]=O(T)\).

Maximality now puts each coefficient within \(r\) of a ternary combination of the selected ones.
Each selected coefficient represents itself. For any other index, an obstruction to adding it must use it with coefficient \(1\) or \(-1\).
Fix a Boolean \(x_0\) with \(|z(x_0)|\le r\).
Subtracting \(z(x_0)\) removes the offset \(b\).
Approximating the coefficients in \(a\cdot(x-x_0)\) now gives, for every Boolean \(x\),
\[
 \left|z(x)-\sum_{e\in E_0}c_e(x)a_e\right|\le(m+1)r,
 \qquad c_e(x)\in\Z,\quad |c_e(x)|\le m.
\]
Only \(O(\log(m+1))\) indices starting at \(j_0\) have \(2^{j-1}<4(m+1)r\).
For every remaining occupied scale, the approximation has relative error at most \(1/4\) on a witnessing input.
Within a residue class modulo four, successive witness magnitudes grow by a factor of at least four.
The approximating magnitudes therefore grow by a factor of at least \(4\cdot3/5>2\).
Each exceeds the sum of all preceding magnitudes, so the \(k\) approximations in this class have \(2^k\) distinct subset sums, even with mixed signs.
Their coefficient vectors lie in \([-km,km]^p\cap\Z^p\) after summation, whence
\[
 2^k\le(2km+1)^p.
\]
If \(p=0\), then \(k=0\). For \(k>0\), the bounds \(m=3n/2\) and \(p=O(T)\) force \(k<m\) for large \(n\), since
\(\log(2km+1)/k\) decreases with \(k>0\) and \(p\log(2m^2+1)=o(m)\).
Substitution gives \(k=O(T\log n)\). Summing over the four classes proves the lemma.
\end{proof}

\section{A smoothed partition and its Fourier parameters}\label{sec:smooth}

A sharp restriction to one dyadic interval would have a slowly decaying Fourier transform.
We instead use overlapping weights whose sum on either side is exactly the indicator of that side.
We choose the number of convolutions so that the Fourier truncation error is exponentially small in \(T\).

For \(k_0=\lceil100T\rceil\), let \(\psi\) be the convolution of \(\ind_{[-3/2,3/2]}\) with \(k_0\) copies of the uniform probability density on \([-1/(2k_0),1/(2k_0)]\).
The function is even, equals one for \(|u|\le1\), and vanishes for \(|u|\ge2\).
Each averaging over a symmetric interval preserves monotonicity on the nonnegative half-line for an even nonincreasing profile.
In particular the weights
\[
 w_+(u)=\ind_{\{u>0\}}\bigl(\psi(u)-\psi(2u)\bigr),\qquad
 w_-(u)=w_+(-u)
\]
lie in \([0,1]\), on their indicated signs with \(1/2\le |u|\le2\).
Telescoping gives, for \(z\ne0\),
\[
 \sum_{j\in\Z}\sum_{\sigma\in\{+,-\}}w_\sigma(2^{-j}z)=1.
\]
On a Boolean input a nonzero factor implies the corresponding SP branch inequality.
The sum for \(j<j_0\) is bounded by the indicator of \(|z|\le2^{j_0}\), and so has expectation at most \(e^{-12T}\) under each of the unsigned laws.

\subsection*{Fourier tails of a single weight}

With \(B_0=100k_0\) we have
\begin{equation}\label{eq:fouriertail}
 |\widehat w_\sigma(t)|\le 6,\qquad
 \int_{|t|>B_0}|\widehat w_\sigma(t)|\,dt\le e^{-30T}.
\end{equation}
The first bound follows from the support and height.
The distributional derivative of one uniform density is a signed measure of variation \(2k_0\).
Differentiating once on each of the \(k_0\) factors gives \(\|\psi^{(k_0)}\|_1\le3(2k_0)^{k_0}\) by convolution.
The difference defining \(w_\sigma\) vanishes near zero, so restriction to one side creates no boundary term there.
Scaling by two and adding the two bounds gives
\(\|w_\sigma^{(k_0)}\|_1\le6(4k_0)^{k_0}\).
The resulting decay \(6(4k_0/(2\pi|t|))^{k_0}\) integrates outside \(B_0\) to at most
\[
 \frac{12B_0}{k_0-1}
 \left(\frac{4k_0}{2\pi B_0}\right)^{k_0}\le e^{-30T}.
\]

\subsection*{An integral for a path of selected weights}

We will work up to depth
\[
 d_*=\left\lfloor\frac{T}{50\log L}\right\rfloor .
\]
For a path of \(d\le d_*\) queries, write \(z_i(x)=a_i\cdot x-b_i+1/2\).
Given one sign and scale per query, the weight and its parameter domain are
\[
 \begin{aligned}
 W(x)&=\prod_{i=1}^d w_{\sigma_i}(2^{-j_i}z_i(x)),\\
 \BB&=\prod_{i=1}^d[-B_0 2^{-j_i},B_0 2^{-j_i}],\qquad
 f(u)=\sum_{i=1}^d u_i a_i\bmod1 .
 \end{aligned}
\]
The measure \(\mu_{\BB}\) is normalized volume on the parameter box, even when many distinct parameters have the same image under \(f\).
The empty product has the one-point parameter space with mass one.

Each weight is continuous and has integrable Fourier transform by \eqref{eq:fouriertail}.
Fourier inversion followed by \(u_i=2^{-j_i}t_i\) gives
\[
 \E W(X_J)=\int_{\BB}D_W(u)\phi_J(f(u))\,d\mu_{\BB}(u)+\mathcal E_J,
 \qquad |\mathcal E_J|\le e^{-20T},
\]
where the density, independent of \(J\), is
\[
 D_W(u)=\mathrm e\!\left(\sum_i u_i(1/2-b_i)\right)
 \prod_{i=1}^d (2B_0)\widehat w_{\sigma_i}(2^{j_i}u_i).
\]
In particular \(|D_W(u)|\le(12B_0)^d\le e^{T/10}\), since \(\log B_0=2\log L+O(1)\).
For \(d\ge1\) the integral omitted on truncation is at most \(d e^{-30T}(12B_0+1)^{d-1}\), by \eqref{eq:fouriertail} and the bound \(\|\widehat w_\sigma\|_1\le12B_0+1\).
This proves the claimed error, uniformly in all offsets and coefficients.

We call the box with its map \emph{admissible} if
\[
 \mu_{\BB}\{u:\|2f(u)\|\le R\}\ge e^{-3T}.
\]
For an inadmissible box, \eqref{eq:decay} on the complementary region gives, for every allowed \(U\),
\begin{equation}\label{eq:smallbox}
 |\E_{\nu_U}W|
 \le B\left[e^{T/10}\bigl(e^{-3T}+e^{-10T}\bigr)+e^{-20T}\right]
 <e^{-2T}.
\end{equation}
Admissibility depends on the scales and query vectors alone. The same box serves for either sign of the last query.

\section{Packing and comparison for nested boxes}\label{sec:boxes}

The image of a box need not be a subgroup, and its pushforward measure need not be translation invariant.
The earlier argument used invariance to pack separated points.
Here we can perform the translations before applying \(f\), at the cost of enlarging the parameter box.

\subsection*{Volume in parameter space}

For an admissible box and \(P_0\ge1\), the cardinality of any subset of \(f(P_0\BB)\) with pairwise distances greater than \(2R\) is at most
\begin{equation}\label{eq:volume}
 e^{3T}(1+P_0/2)^d .
\end{equation}
Indeed, let \(A_0=\{u\in\BB:\|2f(u)\|\le R\}\).
For each separated point we choose a representative \(v\in P_0\BB\).
Here \(2A_0=\{2u:u\in A_0\}\) is a dilation in real parameter space.
Every point of \(v+2A_0\) maps within distance \(R\) of \(f(v)\).
Thus the translates \(v+2A_0\) are disjoint in parameter space and lie in \((P_0+2)\BB\).
Each has volume \(2^d\vol(A_0)\ge2^d e^{-3T}\vol(\BB)\).
Dividing the enclosing volume by this lower bound gives \eqref{eq:volume}.
A maximal separated set again provides a cover of the image by balls of radius \(2R\).
No assumption on the rank of the query vectors has entered.

\subsection*{The two uses of packing}

A relevant point now has the form \(t=f(u)\) for \(u\in\BB\) with \(\|2t\|\le R\).
Its real lift is \(\sum_i u_i a_i\).
For \(k\le L\) witnesses with parameters \(u^{(i)}\), the separation argument of Section~\ref{sec:packing} uses \(\sum_i (2c_i/Q)u^{(i)}\).
This is a convex combination of the \(u^{(i)}\) and the origin, so all the resulting points lie in \(f(\BB)\).
Taking \(P_0=1\) in \eqref{eq:volume} gives
\[
 3T+d\log(3/2)\le4T
\]
as an upper bound on the logarithm of the packing number.
The separation estimate \(n^{1/6}/Q-R/2\) uses only the lifts and residual norms.
It follows again that any collection whose nonempty word sums have weight at least \(n^{1/3}\) has fewer than \(L/100\) members, by considering a first offending prefix.

For the two marking stages of Lemma~\ref{lem:uniform} we now set \(M=\lceil L^4\rceil\).
In the first stage each element is a multiple of \(2t\) by at most \(2/\varepsilon\).
In the second it is a difference of a point and a sum of at most \(L\) chosen representatives.
Thus all binary sums of \(M\) such elements in either stage lie in \(f(P_0\BB)\) with
\[
 P_0=10M(L+1)/\varepsilon .
\]
The logarithm of the cover size in \eqref{eq:volume} is \(O(T+dL)=o(M)\), while \(R^2=o(M)\).
The reverse exposure of fair bits used for \eqref{eq:newcoord} gives probability at most \(e^{-M/16}\) for membership in any one ball of the cover.
This again excludes a sequence of \(M\) choices.
The tolerance \((1+L)\varepsilon\le1/(100M)\) still holds, and the number of marked coordinates still satisfies
\[
 O(M^3 R^2/\varepsilon^2)+Mn^{1/3}<n^{2/5}.
\]
This proves both assertions of Lemma~\ref{lem:uniform} for the relevant points of an admissible box.

\Needspace{9\baselineskip}
\subsection*{Comparison on a chain}

Each admissible box now supplies the graph \(G'\) and recorded shores of Section~\ref{sec:cuts}.
The cut estimate \eqref{eq:tail} and the proof of Lemma~\ref{lem:compare} before its last integration are pointwise in frequency.
For two subsets \(U_1,U_2\) of a retained monochromatic set, each of size at least \(2q+1\), they bound the signed characteristic-function difference by \(2B e^{-10T}\) everywhere on the box.
Integrating with the common density of Section~\ref{sec:smooth} yields
\begin{equation}\label{eq:boxcompare}
 \bigl|\E_{\nu_{U_1}}W-\E_{\nu_{U_2}}W\bigr|
 \le 2B e^{-10T} e^{T/10}+2B e^{-20T}\le e^{-8T}.
\end{equation}
In particular, either sign at the last scale enjoys the same comparison on the same set.

Consider a chain of at most \(L^8\) admissible boxes, each of dimension \(d\le d_*\).
At each step we append parameters or enlarge the last interval without changing its query vector.
We regard shorter parameter lists as padded by zeros.
Every earlier witness then has its original parameters and lift in the current box, even though the retained graphs need not be nested.
In the cumulative argument of Section~\ref{sec:adaptive}, all points used to separate sums of the earlier words thus belong to the current image \(f(\BB)\).
By \eqref{eq:volume} fewer than \(L/100\) cut labels are ever appended.
With \(L^8\) stages in place of \(O(T)\), the surviving set has size at least
\[
 \frac{n}{2^{L/100}}-
 O(L^8)\left(n^{2/5}+2^{L/100}n^{2/3}/h_*+T\right)>n^{9/10}.
\]
This also allows the additional deletions for LP certificates.
As before, all past comparisons remain valid for later subsets.

\section{Selecting a threshold branch}\label{sec:branch}

The larger the distance scale \(2^j\), the shorter its Fourier interval.
Thus testing scales in \emph{decreasing} order of \(j\) has a useful consequence.
When the choice of a sign finally succeeds, the box of that choice already contains the parameter witnesses from all earlier tests at the node.
There is no need to anticipate which branch will succeed.

\begin{proof}[Proof of Theorem~\ref{thm:sp}]
Suppose that the tree has depth at most \(d_*\).
At depth \(d\) we maintain a product \(W\) of the \(d\) selected weights, a processed admissible box, and the corresponding available set \(U\), with
\[
 \E_{\nu_U}W\ge p_d,\qquad p_d=(8L^4)^{-d}.
\]
In particular \(p_d\ge e^{-T/10}\), since \(\log(8L^4)\le5\log L\) for large \(n\) and \(d\le d_*\).
The empty product has mass one and its box needs no deletions.
Every Boolean string with \(W(x)>0\) satisfies all path inequalities so far, though it may violate vertex equations.

At an internal node the next query gives \(z\) and \(j_0\) as in Section~\ref{sec:scales}.
By Lemma~\ref{lem:scales} only \(O(L^3)\) scales \(j\ge j_0\) can contribute. We use the convenient bound \(L^4\) for large \(n\).
Test the occupied scales in decreasing order of \(j\), appending the new parameter to the previous box and enlarging this last interval at each successive test.
For each admissible extension, process its shores as in Section~\ref{sec:boxes}, shrinking the current pool to \(U'\).
Both signs use this same set.
As soon as
\[
 \E_{\nu_{U'}}\!\left[W(x)w_\sigma(2^{-j}z(x))\right]\ge p_{d+1}
\]
for either sign, its branch, product, box and set become the new state.
Inadmissible boxes require no processing.
After padding by zeros the processed boxes form one chain, including the boxes of failed tests.
There are at most \(1+d_*L^4<L^8\) of them along the selected path.

Suppose every test at the node fails.
Evaluate the partition of unity on the \emph{final} pool at this node, a subset of every pool used in the scan.
For the parent box, \eqref{eq:boxcompare} gives mass at least \(p_d-e^{-8T}\) to \(W\).
For each failed admissible test, apply \eqref{eq:boxcompare} on the box where it failed. Failure gives only an upper bound on signed mass, so the transferred mass is at most \(p_{d+1}+e^{-8T}\).
For each inadmissible scale and sign, \eqref{eq:smallbox} bounds the absolute mass by \(e^{-2T}\).
Sum the weights for \(j<j_0\) before estimating them. Their sum is bounded by \(\ind_{\{|z|\le 2^{j_0}\}}\).
Since \(0\le W\le1\), the contribution from these scales is at most \(e^{-12T}\) on each coset and at most \(B e^{-12T}\) in absolute value under the signed law.
Telescoping now gives
\[
 p_d-e^{-8T}
 \le 2L^4\bigl(p_{d+1}+e^{-8T}+e^{-2T}\bigr)+B e^{-12T}.
\]
The main term on the right is \(p_d/4\), and all error terms are \(o(p_d)\).
This contradiction establishes the selection step.
The transfer of each previously failed test used the two-sided estimate \eqref{eq:boxcompare}. Monotonicity of signed mass under restriction would be unjustified.

At a leaf the real relaxation with the path inequalities is empty.
After the \(O(T)\) exceptional vertices of Lemma~\ref{lem:lp} have been discarded, the event of following the path has probability at most \(e^{-10T}\) on each remaining coset.
The support property and \(0\le W\le1\) imply absolute signed expectation at most \(B e^{-10T}\).
By \eqref{eq:boxcompare} for the selected box the signed expectation itself is at least \(p_d-e^{-8T}\).
This is impossible.
Hence the depth exceeds \(d_*\), which is of order \(\log^2 n/\log\log n\).
\end{proof}

\section{Balancing a tree or a computation in small space}\label{sec:balance}

The CP consequences use the simulations of Beame et al.\ \cite[Theorems~13 and~14]{sp}.
To divide a proof tree we query the single output of a subtree. To divide a computation we may have to query its entire live configuration.
Tree size counts line occurrences.
In a DAG-like proof each configuration contains at most \(\ell\) live inequalities.
A step may erase lines and add at most one axiom or one consequence whose premises were live at the start of the step.
The computation starts empty and ends with a contradiction.
The length \(s\) counts steps, independently of bit length.

\begin{proof}[Proof of Corollary~\ref{cor:cp}]
The integral denial of \(a\cdot x\ge b\) is \(a\cdot x\le b-1\).
For every elementary CP inference, its premises together with the integral denial of its conclusion are infeasible over the reals.
For division this follows from
\(\lceil b/d\rceil-1<b/d\).
For addition and positive scaling it follows directly by linearity.
An SP search can therefore work backwards with a conclusion denied, querying the premises until one is denied or all are affirmed.
A denial of an axiom closes immediately, as does affirmation of all the premises.
At the root, denial of the final contradiction is tautological.

For a tree of \(s\) nodes, a proper subtree with between \(s/4\) and \(3s/4\) nodes exists for all sufficiently large \(s\).
Follow the larger child until the size first falls to at most \(3s/4\). Since the arity is at most two, the new size exceeds \((3s/4-1)/2\ge s/4\) for \(s\ge4\).
A query for its output either denies that line, allowing recursion inside the subtree, or affirms it, allowing replacement of the subtree by an available premise.
In the latter case the original conclusion is still denied.
The new sizes are at most \(3s/4\) and \(3s/4+1\), respectively.
Direct backward search handles bounded sizes, so the depth is \(O(\log(s+1))\).
Input axioms reused at several leaves may be copied at constant-factor cost for binary rules.
An explicitly written positive integer combination may likewise be expanded into unary scalings and binary sums at cost linear in its premise occurrences.

\Needspace{8\baselineskip}
For a time interval of a computation, suppose that its initial configuration is affirmed and a designated line in its final configuration is denied.
We query the midpoint configuration until some line is denied or all lines are affirmed.
A denied midpoint line gives the required target for recursion on the first half.
If all are affirmed they supply the starting configuration for the second half, with the original target still denied.
For a single step a retained line yields an immediate contradiction, and a new line is handled by the inference observation or the axiom case.
The empty initial configuration and denial of \(0\ge1\) start the recursion.
Each halving costs at most \(\ell\) queries, for total depth \(O(\ell\log(s+1))\).
Together with Theorem~\ref{thm:sp} these bounds prove the corollary and hence the Main theorem.
\end{proof}

\section{Obstructions and open problems}\label{sec:open}

\subsection*{Can a DAG reuse enough inequalities to achieve polynomial length?}

Theorem~\ref{thm:upper} gives an explicit quasipolynomial upper bound in ordinary CP.
At bounded degree the bound of Dadush and Tiwari~\cite[Theorem~3]{dt} already excludes \(2^{n^\varepsilon}\) lower bounds for every fixed \(\varepsilon>0\).
Whether unrestricted DAG-like CP has polynomial-length refutations for all odd-charge subcubic Tseitin formulas, or requires superpolynomial length on some family, remains open.

A midpoint in a tree exposes one inequality, while a midpoint in a computation may expose every live inequality.
Affirming \(x\ge1\) alone, for example, cannot justify a subsequent use of \(x+y\ge2\) based also on the retained line \(y\ge1\), as \(x=1,y=0\) shows.
The bound in Corollary~\ref{cor:cp} is compatible with \(s=n^2\) and \(\ell=\lceil\log n\rceil\).
The traversal in Part~I attains logarithmic line space, but its length on cubic graphs is quasipolynomial.
Dadush and Tiwari~\cite[Theorem~4]{dt} turn an enumerative tree \(\mathcal T\) into a sequence of at most \(2|\mathcal T|-1\) Chv\'atal--Gomory directions.
Realizing a direction by elementary CP inferences can take several rows.
The construction gives an upper bound, so a lower bound on \(|\mathcal T|\) yields no converse for CP length.

The form of a line also matters. If an affine form \(Z\) takes values \(t-1\) and \(t+1\) at two points, their midpoint has value \(t\).
The disjunction \(Z\le t-1\) or \(Z\ge t+1\) retains both points and excludes the midpoint, which no single halfspace can do.
Allowing such disjunctions, introducing Boolean carries, or multiplying variable-dependent expressions changes the proof system.

\subsection*{Can the tree-like lower bound be exponential?}

On the cubic family, Corollary~\ref{cor:cp} gives a lower bound of \(\exp(\Omega(\log^2 n/\log\log n))\), while exhaustive search gives an upper bound of \(2^{O(n)}\).
Indeed, each complete Boolean pattern violates a clause.
Adding the missing nonnegative literals gives \(D_u\ge1\) for that full pattern \(u\).
Pairing patterns and eliminating one bit at a time as in Part~I yields a tree with \(O((m+1)2^m)\) lines.
Whether \(2^{\Omega(n)}\) lines are necessary remains open.
Even an \(\Omega(\log^2 n)\) SP depth bound, combined with the tree simulation alone, would give only a quasipolynomial lower bound on tree-like length.

\subsection*{How much does a threshold save over enumeration?}

If the relaxation implies \(a\cdot x\le b+1/2\) for integral \(a,b\), the SP test \(a\cdot x\ge b+1\) closes one side while retaining all values at most \(b\) on the other.
The number of equality children needed to represent the latter side can be its full integer width.
Our proof pays for a sign and a distance scale instead.

\Needspace{10\baselineskip}
Even a prefix meeting the mass bound of Section~\ref{sec:branch} can spread its mass over many scales at the next query.
Let \(k=\lfloor L\rfloor\). By Section~\ref{sec:graph}, choosing one edge at each of \(2k\) well-separated vertices gives independent fair bits \(x_1,\ldots,x_k,y_1,\ldots,y_k\) under every \(X_J\).
With \(S=\sum_i y_i\), the path affirms \(x_i\ge1\) for each \(i\), then \(S\ge1\) and \(-S\ge-1\).
At scale \(j=-1\) the positive weight of an integral inequality is exactly the indicator of equality on Boolean inputs, since \(w_+(1)=1\) and \(w_+(u)=0\) for \(u\ge2\).
Thus \(W\) selects the \(k\) patterns on these bits with all \(x_i=1\) and just one \(y_i=1\).
Each has mass \(4^{-k}\) under every \(\nu_U\), so \(\E_{\nu_U}W=k4^{-k}\ge p_{k+2}\).
All earlier prefixes also meet their bounds, with mass \(2^{-i}\) after \(i\le k\) queries and \(k4^{-k}\) after the next one.
In particular their boxes are admissible by \eqref{eq:smallbox}.

The next query is \(\sum_{i=1}^k(-16)^i y_i\ge0\).
Both signs occur, and each pattern extends to a point of the relaxation by setting all unselected edges to \(1/2\), since each vertex then has at least two incident half-integral bits.
The magnitudes \(|(-16)^i+1/2|\) grow by a factor greater than four, so one dyadic weight can retain at most \(1/k\) of the mass, even if the pool is changed.
This costs at least \(\log k\) in log mass at a single step.
A sign alone may retain many of these patterns. The example neither forces the path to reach this prefix nor shows that the loss can recur.
Closing the \(O(\log\log n)\) gap in SP depth remains open.

There is a separate difficulty for SP size. A tree of polynomial size can have a path of polynomial length, along which the guarantee \((8\log^4 n)^{-d}\) falls below our error bounds.
Whether these formulas admit polynomial-size SP refutations remains open.

\section*{Scope of the finite checks}

The program \texttt{verify.py} constructs elementary CP proofs with precomputed interval bounds.
A separate replay routine checks each inference against the box and forbidden-pattern axioms and the three rules.
The examples include every odd-charge labeled simple graph of order one through four, a parallel-edge graph and larger cubic graphs.
Further finite checks cover the cycle difference, a cut expansion on six vertices, signed moments and total variation, the dyadic partition and local return paths.
The proofs above establish uniform expansion and the lower bounds for arbitrary refutations.

\section*{Formalization}

The \href{https://doi.org/10.5281/zenodo.25814127}{Lean~4 development} (companion archive \texttt{tseitin-cutting-planes-lean4-v103.tar.gz}) proves the Main theorem and each numbered theorem, lemma and corollary.
The guide \texttt{SCOPE.md} matches each statement to its formal declarations and hypotheses.
For Theorem~\ref{thm:upper}, Lean proves the existence of a script with the stated bounds. The logarithmic line-space traversal is a separate argument in Part~I.
The formal proofs use a direct Fourier bound for expansion, a counting argument for Lemma~\ref{lem:scales} and finite cyclic Fourier inversion for Theorem~\ref{thm:sp}.
They give the same asymptotic conclusions with different constants and cutoffs.

\section*{Author contributions and use of AI}

Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript and the Lean~4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean~4 formalization, verification scripting, and manuscript drafting.

\end{document}